\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,xcolor}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.62in,centering]{geometry}
\definecolor{linkpink}{RGB}{211,44,126}
\usepackage[colorlinks=true,allcolors=linkpink,bookmarksnumbered]{hyperref}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\coL}{\operatorname{coLie}}
\newcommand{\sh}{\mathbin{\mathrm{sh}}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\bd}{\bar\delta}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Depth in critical weight]{On Goncharov's depth conjecture in critical weight}
\author{Shixuan Liang}
\hypersetup{pdfauthor={Shixuan Liang},pdftitle={On Goncharov’s Depth Conjecture in Critical Weight}}
\date{Working draft, 13 December 2026. Arguments under review.}
\begin{document}
\begin{abstract}
We study the iterated truncated cobracket on formal multiple polylogarithms of weight $2k$ and depth $k$ over a field of characteristic zero. We give an argument identifying its kernel with the span of the classes of $\Li^{\LL}_{k;1,\ldots,1}(1,x_2,\ldots,x_k)$. This would imply the higher Gangl formula and reduce injectivity to the higher Nielsen relations. We treat the latter relations with at most two arguments different from one in every depth $k\ge3$. In weight eight the remaining case is reduced to an integer identity involving 142 alternating sums of quadrangulations. We include the coefficients and a finite verification procedure.
\end{abstract}
\maketitle
\begingroup
\linespread{0.75}\small
\enlargethispage{30pt}\tableofcontents
\endgroup
\clearpage

\section{Introduction}
\subsection{The critical degree}
When can a sum of multiple polylogarithms of depth $k$ be expressed in smaller depth, up to products? Goncharov proposed a criterion in terms of the motivic Lie cobracket \cite[Conjecture 7.6]{G}. We work with the formal Lie coalgebra $\LL(F)=\LL^{\mathrm f}(F)$ of \cite{CMRR}, over a field $F$ of characteristic zero and with rational coefficients throughout.

Write $D$ for depth. After discarding weight-one factors, a $k$-fold cobracket in weight $n$ has output weights $n_1,\ldots,n_k$ with
\[
 n_1+\cdots+n_k=n,\qquad n_i\ge 2.
\]
The first possible weight is $2k$. In that weight every factor has weight two. This makes it possible to ask for a description of the entire kernel using only the functional equations of the dilogarithm. Put
\[
 V_k=\gr^D_k\LL_{2k}(F),\qquad
 \Delta_k=\bd^{[k-1]}:V_k\longrightarrow\coL_k(B_2(F)).
\]
Here $B_2(F)$ denotes the space of dilogarithm classes, with the five-term presentation. We do not take the kernel of its weight-two cobracket.

\subsection{Previous work}
Gangl's formula in weight four \cite[Theorem 17]{Ga} lifts the dilogarithm five-term relation to depth two. Rudenko's quadrangulation formula \cite{R} gives the general depth bound $\lfloor n/2\rfloor$. Thus $V_k$ is the last potentially nonzero depth quotient in its weight. Charlton, Gangl, Radchenko and Rudenko prove surjectivity in all weights over quadratically closed fields \cite[Theorem 5]{CGRR}. In the critical weight, surjectivity over our ground field follows directly from \eqref{delta}. The question here is which classes map to zero.

Matveiakin and Rudenko \cite[Conjectures 4.3 and 4.4]{MR} separate the two-term symmetries from the five-term relation. They prove the higher Gangl formula for $k=3$ after imposing the two-term symmetries. Charlton \cite[Theorems 5.19 and 5.35]{C} proves the Nielsen and anharmonic relations in weight six. In particular, the five-point permutation argument attributed there to Radchenko \cite[Proposition 5.32]{C} illustrates how a finite orbit can force a symmetry. We use five-point permutations to control the last two entries of a word of arbitrary length.

\subsection{Main statements}
For $z_j\in F^\times$ write
\[
 L_k(z_1,\ldots,z_k)=
 [\Li^{\LL}_{k;1,\ldots,1}(z_1,\ldots,z_k)]\in V_k,
 \qquad
 N_k=\langle L_k(1,z_2,\ldots,z_k)\rangle_{\Q}.
\]
The subscript $k$ on $L$ will usually be suppressed. Our proposed results are as follows.

\begin{main}[The critical kernel]\label{A}
For $k\ge2$ the sequence
\[
 0\longrightarrow N_k\longrightarrow V_k
 \xrightarrow{\ \Delta_k\ }\coL_k(B_2(F))\longrightarrow0
\]
is exact.
\end{main}

The distinction between an argument equal to $1$ and an argument that is merely invertible is important here. All arguments are invertible. The distinguished value $1$ gives a zero dilogarithm class but need not a priori kill the longer word.

\begin{main}[Two varying arguments]\label{B}
If $k\ge3$ and at most two of $z_1,\ldots,z_k$ differ from $1$, then $L_k(z_1,\ldots,z_k)=0$.
\end{main}

\begin{main}[Weight eight]\label{C}
The iterated truncated cobracket induces an isomorphism
\[
 \gr^D_4\LL_8(F)\ \xrightarrow{\ \sim\ }\ \coL_4(B_2(F)).
\]
\end{main}

\subsection{The higher Gangl formula}
Fix $T=(z_2,\ldots,z_k)$. Let $Z_k$ be the span in $V_k$ of the two families
\[
 L_k(x,T)+L_k(1-x,T),\qquad
 L_k(x,T)+L_k(x^{-1},T),
\]
where all displayed arguments are nonzero. Write $G_k=V_k/Z_k$. The higher Zagier formulas assert that $Z_k=0$. The higher Gangl formula asks whether the induced map on $G_k$ is an isomorphism \cite[Conjectures 4.3 and 4.4]{MR}.

There are two immediate inclusions
\[
 N_k\subseteq Z_k\subseteq\ker\Delta_k.
\]
Indeed, setting $x=1$ in the inversion sum gives $2L_k(1,T)$, and the two sums vanish under $\Delta_k$ by the dilogarithm symmetries. Theorem~\ref{A} identifies the outer terms. Its consequence, Corollary~\ref{gangl}, is therefore
\[
 G_k \ \xrightarrow{\ \sim\ }\ \coL_k(B_2(F)).
\]
In particular, the only additional assertion needed for injectivity on $V_k$ is the single family of relations $L_k(1,T)=0$ for all $T$. The distinction between these two assertions governs the proof.

\subsection{Strategy of proof}
The map we want to construct sends a tensor of dilogarithm classes to the corresponding word $L_k$ modulo $N_k$. The difficulty is to show that changing a representative in one tensor factor does not change the resulting class. In Section~\ref{kernel} we first obtain the two-term symmetries in each position from configurations of five points. We then use an alternating deletion identity to insert the five-term relation in a single position. This gives an inverse to the cobracket on the quotient.

For Theorems~\ref{B} and~\ref{C} we return to $V_k$. A quadrilateral with coincident opposite vertices now contributes the letter $[1]$. Section~\ref{two} keeps track of these letters while moving two varying arguments through a word. In weight eight, Theorem~\ref{B} accounts for three of the four patterns in \cite[Example 2.23]{C}. The remaining pattern is $L_4(t,u,v,1)$. Section~\ref{eight} reduces it to a finite identity on six marked points. Appendix~\ref{table} records the coefficients so that verification requires no search.

\subsection{Subsequent work}\label{future}
The passage from weight eight to higher weights raises two separate questions. How many arguments can vary independently? How can one control all the positions of the arguments equal to $1$? To distinguish them, put
\[
 N_k^j=\langle L_k(z_1,\ldots,z_k)\mid
                \#\{i:z_i=1\}\ge j\rangle_{\Q}.
\]
Thus $N_k^1=N_k$ by shuffle, and Theorem~\ref{B} gives $N_k^{k-2}=0$. In weight eight only $N_4^1/N_4^2$ remains. Already in weight ten there are two successive quotients to study.

In companion drafts we study the insertion of copies of $[1]$ by attaching a variable to each gap between successive varying arguments, including the two ends. Shuffle makes the resulting polynomial invariant under simultaneous translation of the gap variables. A second family of identities comes from varying the lengths of alternating blocks of marked points. The first application pursued there is the extension of Theorem~\ref{B} to three varying arguments in every depth $k\ge4$.

The companion drafts also give proposed proofs of the vanishing of $N_k^1$ for $k=5,6,7$. They combine the insertion identities with the action of permutations of marked points and projections onto eigenspaces of the order-three transformation $x\mapsto (x-1)/x$. At $k=8$ the corresponding argument addresses only $N_8^1/N_8^2$ among the first four quotients. The higher-weight arguments remain under review. No result in this paper depends on them.

\section{Formal polylogarithms and words}
\subsection{Conventions}
Let $\HH(F)$ be the graded connected Hopf algebra of formal multiple polylogarithms and put $\LL(F)=\HH_+(F)/\HH_+(F)^2$. We use the iterated integral convention of \cite[Sec.~4.1, (23)]{CMRR}. If $b_j=z_1\cdots z_j$ and $b_0=1$, the representative of $L_k$ is
\[
 (-1)^k I^{\LL}(0;0^k,b_0,b_1,\ldots,b_{k-1};b_k).
\]
The semicolon in the index separates the number of initial zeros from the usual indices. The integral has weight $2k$. An equality in $V_k=D_k\LL_{2k}/D_{k-1}\LL_{2k}$ ignores products and terms of depth at most $k-1$.

Write $[z]$ for a basis vector of $\Q[F^\times]$, $e=[1]$ and $1_{\rm w}$ for the empty word. Concatenation denotes tensor product. The distinction between $e$ and $1_{\rm w}$ will matter in Section~\ref{two}. Extend $L$ linearly to words of length $k$.

\subsection{Shuffle relations}
Write $U\sh V$ for the sum over interleavings, with multiplicities. The quasi-shuffle and inversion identities \cite[Sec.~2.3]{C}, \cite[Sec.~4]{CMRR} give
\begin{equation}\label{shuffle}
 L(U\sh V)=0\quad (|U|,|V|>0),\qquad
 L(iZ)=(-1)^k L(Z),
\end{equation}
where $i$ inverts every entry. Merged letters have smaller depth. We use the simultaneous inversion only. Independent inversion is part of what we seek to prove.

For a distinguished letter $x$ one has
\begin{equation}\label{move}
 L(UxV)=(-1)^{|V|}L((U\sh V^{\rev})x).
\end{equation}
Indeed the sum over $V=AB$ of $(-1)^{|B|}(UxA)\sh B^{\rev}$ equals $(U\sh V^{\rev})x$ times $(-1)^{|V|}$ after cancellation of words with a nonempty suffix following $x$. To see the cancellation, fix the part of $V$ that has passed to the left of $x$ in reversed order. For the remaining initial segment $T$ the suffix sum is $\sum_{T=CD}(-1)^{|D|}C\sh D^{\rev}$, zero for $T$ nonempty by the shuffle antipode identity. Only $B$ empty contributes on the left after applying $L$. Reversal gives the corresponding formula at the first position. In particular $N_k$ contains every word with an $e$ in any position.

\subsection{The cobracket}
For a rational vector space $E$, use the presentation of $\coL_k(E)$ by $E^{\otimes k}$ modulo all shuffles of two nonempty words. The truncated cobracket omits summands with a weight-one factor. We normalize its iterate by
\begin{equation}\label{delta}
 \Delta_k L(z_1,\ldots,z_k)=
 \{z_1\}_2\otimes\cdots\otimes\{z_k\}_2\pmod{\text{shuffles}}.
\end{equation}
This is the critical-weight formula of \cite[Sec.~4.1]{MR} and \cite[Lemma 2.19]{C}. In particular $N_k\subseteq\ker\Delta_k$. We shall use the presentation of $B_2(F)$ in \cite[Proposition 2.4]{MR}. Its generators satisfy $\{1\}_2=0$ and
$\{z\}_2=-\{1-z\}_2=-\{1/z\}_2$ for $z\ne0,1$. The remaining relation is the alternating sum on five points.

\section{Degenerations of quadrangular polylogarithms}
\subsection{Removing an ear}
For points on $\PP^1(F)$ let
\[
 Q(a,b,c,d)=\frac{(a-b)(c-d)}{(b-c)(d-a)}.
\]
Values at infinity are interpreted by limits. For a list $X=(x_0,\ldots,x_{2m+1})$ let $X[j,h]$ denote the list obtained by removing the $h$ entries immediately after $x_j$. Write $Q_j=Q(x_j,x_{j+1},x_{j+2},x_{j+3})$. Put $P_0=1_{\rm w}$ and
\begin{equation}\label{ears}
 P_m(X)=\sum_{j=0}^{2m-2}(-1)^j
 P_{m-1}(X[j,2])\otimes[Q_j^{(-1)^j}].
\end{equation}
For an odd list $Y$ of length $2k+3$, set
\begin{equation}\label{odd}
 E(Y)=\sum_{j=0}^{2k+2}(-1)^jP_k(Y\setminus j).
 \qquad L(E(Y))=0.
\end{equation}
Here $Y\setminus j$ deletes the entry in position $j$, counting from zero. The parity is recomputed after deletion.

We recall the passage from the polygon formulas to \eqref{ears} and \eqref{odd}. Root each quadrangulation at the edge joining the first and last vertices. In maximal word length, the quasi-shuffle of the branches becomes an ordinary shuffle. Each ordering reads parents before children. Its last face is an ear, and removing it preserves the parity of all surviving vertices. An odd initial index contributes an inverse cross-ratio and a minus sign. This gives \eqref{ears} up to a common sign, by \cite[Proposition 4.3 and Theorem 5.8]{R}. In \cite[Proposition 3.6]{MR} take weight $2k$ and $2k+3$ marked points. Terms omitting more than one point have smaller depth, leaving \eqref{odd}. See also \cite[(20)--(23)]{C}.

\subsection{Specialization and spanning}
We use the specialization maps of \cite[Corollary 9 and Proposition 31]{CMRR} and the depth drop of \cite[Lemma 2.5]{MR}. A word with a parameter of nonzero valuation specializes to zero in the top depth quotient, even if several parameters degenerate. For unit parameters specialization takes residues. In particular a word containing a fixed $e$ specializes into $N_k$. We can thus specialize identities in $V_k$ and in $W_k=V_k/N_k$ separately.

\begin{lemma}\label{span}
The classes $L(z_1,\ldots,z_k)$ span $V_k$.
\end{lemma}
\begin{proof}
Here is a polarization argument for the spanning assertion in \cite[Sec.~4.1]{MR}. Take a correlator $\operatorname{Cor}(x_0,\ldots,x_{2k})$. Over $F(t)$ set $a=t^{-1}$ and form the quadrangular polylogarithm of weight $2k$ at $(x_0,\ldots,x_{2k},a)$. Sum over replacing any subset of the first $2k+1$ entries by $a$, with sign $(-1)$ per replacement. Perturb each position $j$ by $t^{j+1}$ in every summand, including the last position.

In the correlator expansion \cite[(3.4)]{MR} a term missing any of the first $2k+1$ positions cancels. The surviving index list must use each of them exactly once, in order, with coefficient one. The empty replacement gives the specified correlator upon specialization unless all points coincide, when the assertion is immediate. With both replaced and unreplaced positions, scaling by $t$ gives only two residue values. If all positions were replaced, first subtract $a$ and divide by $t$, with the same two-value conclusion. Translate the more frequent value to zero. At most $k$ entries remain nonzero, so the resulting correlator has depth at most $k-1$ by \cite[Sec.~4.1]{CMRR}. On the other hand the quadrangulation expansion \cite[(3.7)]{MR} gives only $L$-words in maximal depth. Specializing these proves the claim since the correlators span.
\end{proof}

\begin{lemma}[Collision rule]\label{collision}
Suppose the odd list has no equal cyclic neighbours. In computing \eqref{odd} in $V_k$, discard any term having a face with equal adjacent labels. A face with equal opposite labels and no adjacent equality contributes $e$ with the sign prescribed by \eqref{ears}. In $W_k$ every face with a repeated label can therefore be discarded.
\end{lemma}
\begin{proof}
Move the labels into an affine chart and perturb occurrence $j$ by $t^{j+1}$. Each deletion creates at most one boundary edge with equal labels. For a fixed quadrangulation retain in its dual tree just the edges dual to internal edges with equal endpoints. Add a half-edge at a face for each such boundary edge. If a component on $h$ faces had every degree at least two, it would require at least $2h-2(h-1)=2$ half-edges. Thus whenever any equal edge occurs, some face has exactly one such edge. Its cross-ratio tends to zero or infinity and the entire term drops in depth. This argument avoids assigning a value to a face with three coincident vertices. Without an equal edge an opposite coincidence gives cross-ratio one directly.
\end{proof}

\subsection{Alternating lists}
Until the end of Section~\ref{kernel} work in $W_k$. Write $abcd$ for the letter of the cross-ratio of the four labels shown. Let $A_j$ be the alternating string of $j$ labels beginning with $0$ and continuing with $1,0,1,\ldots$. The labels $0,1$ stand for distinct points. Define
\[
 i(z)=1/z,\qquad r(z)=1-z,\qquad g(z)=z/(z-1)=iri(z).
\]
These are the three transpositions in the anharmonic group $S_3$. Write $\tau$ for the operation applying $g,r,g,r,\ldots$ from the left. Consider the lists
\begin{equation}\label{lists}
 A_{k+2},2,3,\ldots,k+2
 \qquad\text{and}\qquad
 A_{k+1},2,m,3,\ldots,k+2\quad(m=0,1).
\end{equation}

\begin{lemma}\label{alt}
For $Z$ with entries in $F\setminus\{0,1\}$ one has
\[
 L(\tau Z)=(-1)^kL(Z).
\]
\end{lemma}
\begin{proof}
Each contributing face contains at most two vertices labelled $0$ or $1$. An interior vertex of an alternating run is incident to at least two faces, since otherwise its two equal neighbours share a face. Thus the number of occurrences of the two labels plus the number of interior vertices of the run is at most $2k$.

For the first list in \eqref{lists}, deletion inside the run creates equal neighbours and deletion outside violates this bound. Deleting either endpoint leaves an alternating run of length $k+1$ followed by $k+1$ other points. Only the window starting at $k-1$ can be removed. Earlier windows contain repetitions and later ones leave too many incidences for $k-1$ faces. Induction gives a unique ordering.

The two words differ by interchanging the alternating labels. Swapping the first two entries of a cross-ratio acts by $g$ and inversion conjugates $g$ to $r$. The deletion signs have ratio $(-1)^{k+1}$. This proves the assertion for generic words. Fix the alternating points and the last external point. Solving successively for the external points in reverse order realizes prescribed letters by fractional linear equations. Any accidental coincidences can be treated by specializing generic letters.
\end{proof}

\subsection{Four-term relations}
For a prefix $A$ of length $k-2$ put
\[
 f_A(p,t)=
 \begin{cases}
 L(A,p,1/t)& k\text{ even},\\
 L(A,1/p,t)& k\text{ odd}.
 \end{cases}
\]
Suppress the prefix and write $D_s(p,t)=f(p,t)+f(p,st)$ for $s=i,r,g$, with $st=s(t)$. Lemma~\ref{alt} and \eqref{shuffle} give
\begin{equation}\label{cov}
 f_{\tau A}(p,t)=(-1)^k f_A(gp,gt),\qquad
 f_{iA}(p,t)=(-1)^k f_A(ip,it).
\end{equation}
Thus any homogeneous linear identity valid for every prefix holds also for $f(sp,st)$, $s\in S_3$.

\begin{lemma}\label{four}
For generic $p,t$ set
\[
 B=\frac{t-p}{t-1},\qquad u=\frac{p-t}{p},\qquad v=B/p.
\]
Then
\begin{equation}\label{fourid}
 D_r(p,t)=D_g(B,u),\qquad D_i(p,t)=D_g(B,v).
\end{equation}
\end{lemma}
\begin{proof}
In the second list of \eqref{lists}, deletion of $m$ gives the unique ordering above. The same incidence bound excludes ordinary external deletions, and the interior deletions of the alternating run give zero. After deleting an endpoint the list starts with $k$ alternating labels $B_1,\ldots,B_k$ followed by $2,m,3,4,\ldots$. The first ear is either $(2,m,3,4)$ or $(B_k,2,m,3)$. An earlier one repeats a label and a later one leaves at least $(k+1)+(k-2)>2(k-1)$ incidences. The latter of the two admissible ears requires $B_k\ne m$, which selects just one endpoint. After this step the ordering is forced.

Here is the full sign computation. Write $[A;x,y]=L(A,x,y)$ and $A'=\tau A$. Each row sums to zero up to a common sign. The prefix $A$ comes from the run beginning with $0$ in even length and $1$ in odd length.
{\scriptsize
\[
\begin{array}{cc|rrrr}
 k&m&\multicolumn{4}{c}{\text{terms in the boundary}}\\ \hline
 \mathrm{ev}&0&-[A';0142,0243]&+[A;0134,0213]&-[A;0124,0243]&+[A;0134,0231]\\
 \mathrm{ev}&1&+[A';0143,0312]&-[A';0142,1243]&-[A;0124,1243]&+[A;0134,0231]\\
 \mathrm{odd}&0&-[A;0431,0312]&+[A;0421,0342]&-[A';0241,0342]&+[A';0341,0123]\\
 \mathrm{odd}&1&+[A;0421,1342]&+[A';0341,0213]&-[A';0241,1342]&+[A';0341,0123]
\end{array}
\]}

Take the first five points to be $(\infty,0,1-t,1,1-p)$. For instance $0134=p$, $0231=1/t$, $0124=B$, $0243=1/u$, $1243=1/v$. In odd length $0431=1/p$, $0421=1/B$, $0342=u$, $1342=v$. Substitution and \eqref{cov} give \eqref{fourid}. With point $4$ fixed the later points realize an arbitrary prefix as in Lemma~\ref{alt}. This includes the empty prefix.
\end{proof}

\section{The kernel in critical weight}\label{kernel}
\subsection{Five marked points}
Normalize a quintuple $X$ by sending its first three points to $0,1,\infty$, and let $p,t$ be the remaining coordinates. Write $D_s[X]=D_s(p,t)$ and let $X_{14320}$ denote the reordering $(x_1,x_4,x_3,x_2,x_0)$, and similarly for any permutation.

\begin{lemma}\label{swap}
For each transposition $s$, $D_s$ is symmetric in its arguments and invariant under $s$ in either argument separately.
\end{lemma}
\begin{proof}
In this notation \eqref{fourid} reads
\[
 D_i[X]=D_g[X_{14320}],\qquad D_r[X]=D_g[X_{23410}].
\]
Indeed on $(0,1,\infty,p,t)$ the normalizing transformations are
$z\mapsto B(z-1)/(z-p)$ and $z\mapsto(t-p)/(t-z)$, giving $(B,v)$ and $(B,g(u))$ respectively. The last $g$ makes no difference to $D_g$.

By \eqref{cov}, permuting the first three labels conjugates the rules. More explicitly, if the new coordinates are $(sp,st)$, use the rule for $f(s^{-1}\cdot,s^{-1}\cdot)$ on the reordered list. The subscript $h$ becomes $s^{-1}hs$ and the reordering is conjugated accordingly. Conjugating the first rule by $21034$ gives $D_i[X]=D_r[X_{34102}]$. Follow the cycle
\[
 D_r\xrightarrow{23410}D_g\xrightarrow{40321}D_i
 \xrightarrow{34102}D_r.
\]
The composite is $43201$ and its square is $10243$. Hence
$D_r(p,t)=D_r(1-t,1-p)$. Invariance under $r$ in the second variable now gives symmetry and first-variable invariance. Conjugation proves the other two cases. The final identities extend to coincident coordinates away from $0,1,\infty$ by specialization. Only these final identities need to be specialized.
\end{proof}

\subsection{The sign representation}
Set $E=\Q[F\setminus\{0,1\}]$, with the letterwise action of $S_3$. Decompose it as $E_+\oplus E_0\oplus E_-$ into the trivial, standard and sign isotypic summands. Put $M=E_+\oplus E_0$.

\begin{prop}\label{last}
For every prefix $A$ one has
\[
 L(A,E_-,M)=0,\qquad L(A,x,y)=L(A,y,x)\quad (x,y\in M).
\]
\end{prop}
\begin{proof}
Extend $f=f_A$ bilinearly. By Lemma~\ref{swap},
\[
 f((1-s)x,(1+s)y)=0,\qquad f(x,(1+s)y)=f(y,(1+s)x).
\]
The class sum $J=i+r+g$ acts by $3,0,-3$ on the three summands in the indicated order. If $x\in E_-$, summing the first equation gives $2f(x,(3+J)y)=0$. Since $3+J$ is invertible on $M$, $f(E_-,M)=0$. Taking $y\in E_+$ gives $f((3-J)x,y)=0$, so $f(E_0,E_+)=0$. The second equation gives
\[
 f(x,(3+J)y)=f(y,(3+J)x).
\]
Consequently $f(E_+,E_0)=0$ and on each of $E_+$ and $E_0$ the restriction is symmetric. On $M$ we therefore have $f(x,y)=f(y,x)$ and, by the unsummed equation, $f(sx,y)=f(x,sy)$. Take $s=i$ to move the inversion in the definition of $f$ between the two arguments. This proves both claims. We have not assumed $f(M,E_-)=0$.
\end{proof}

\subsection{Eliminating the other summands}
\begin{lemma}\label{tail}
A multilinear map on words of length $d\ge2$ which kills nontrivial shuffles and is symmetric in the final two letters vanishes.
\end{lemma}
\begin{proof}
Fix the last letter $w$ and let $C$ be the resulting map on $m=d-1$ positions. Shuffle a single letter $s$ with $Uw$, where $|U|=m-1$. The insertion after $w$ gives $C(Us)$ by symmetry. The other insertions give $C(R(Us))$, where $R$ sums the permutations moving the last position to each possible position. Hence $C(1+R)=0$.

The inverse permutations sum to the operator $T$ which moves a chosen position to the end. Let $T_j$ sum over ordered choices of $j$ distinct positions moved to the end in the order chosen. Then
\[
 T_0=1,\quad T_1=T,\quad TT_j=jT_j+T_{j+1},\quad T_{m+1}=0.
\]
The final choice either adds a new position or selects a previously moved one. In the latter case its former place can be chosen in $j$ ways. Thus $\prod_{\ell=0}^m(T-\ell)=0$. Inversion in the group algebra gives the same polynomial for $R$. In particular $1+R$ is invertible over $\Q$.
\end{proof}

\begin{prop}\label{sign}
In $W_k$ every argument independently satisfies
\[
 L(\ldots,z,\ldots)=-L(\ldots,1-z,\ldots)
                  =-L(\ldots,1/z,\ldots).
\]
\end{prop}
\begin{proof}
Split each entry into its $E_-$ and $M$ components. Words entirely in $M$ vanish by Proposition~\ref{last} and Lemma~\ref{tail}. For a word containing a sign letter and ending in $M$, induct on the length $d$ of the terminal run in $M$. The case $d=1$ is Proposition~\ref{last}. Fix a prefix $A$ ending in $E_-$ and consider $B\mapsto L(AB)$ on $M^{\otimes d}$. For $B_1,B_2$ nonempty of total length $d$, expand $L((AB_1)\sh B_2)=0$. If any letter of $B_2$ precedes the last sign letter, the terminal run has length between $1$ and $d-1$. The surviving terms give $L(A(B_1\sh B_2))=0$. The map is symmetric in its last two letters and Lemma~\ref{tail} applies again. Finally \eqref{move} moves any chosen $M$ letter to the end. Thus only the sign projection survives in every slot.
\end{proof}

\subsection{The five-term relation}
Let $q(a,b,c,d)$ denote the cross-ratio letter modulo the two sign symmetries, extended by zero on repeated points. It is alternating, as is
\[
 R(v_0,\ldots,v_4)=\sum_{j=0}^4(-1)^j q(v_0,\ldots,\widehat v_j,\ldots,v_4).
\]
We shall show that $R$ vanishes in each slot of $L$ in $W_k$. We do not yet impose $R=0$ on letters.

In this alphabet inversion cancels the sign in \eqref{ears}. Write
$S_m=\partial P_m$ for alternating deletion. Then $S_1=R$. We need a
version of the recursion before passing to the shuffle quotient
(cf.\ \cite[Proposition 4.5]{MR}). For $X=(x_0,\ldots,x_{2m+2})$ put
$Q_j=q(x_j,\ldots,x_{j+3})$ in this alphabet. For $m\ge2$ we have
\begin{align}
 S_m(X)={}&\sum_{j=0}^{2m-1}S_{m-1}(X[j,2])\otimes Q_j\notag\\
 &+\sum_{j=0}^{2m-2}(-1)^jP_{m-1}(X[j,3])\otimes R(x_j,\ldots,x_{j+4})\notag\\
 &-P_{m-1}(x_3,\ldots,x_{2m+2})\otimes Q_0\notag\\
 &-P_{m-1}(x_0,\ldots,x_{2m-1})\otimes Q_{2m-1}.
 \label{rec}
\end{align}

To see this, delete a point and then choose an ear. If the ear was
already consecutive in $X$, the deleted point lies outside its four
vertices. These terms occur in the first sum with the correct signs,
since removing two interior vertices preserves parity. That sum also
deletes the two endpoints of each ear. We must subtract these extra
terms.

For two consecutive ears starting at $j$ and $j+1$, pair the deletion
of the right endpoint of the first with the deletion of the left
endpoint of the second. Both endpoints have index $j+1$ in their
respective shortened lists. After subtraction, the pair contributes
$(-1)^j P_{m-1}(X[j,3])\otimes(Q_j+Q_{j+1})$. The other three terms
of the five-term sum come from deleting one of the three interior
points of this five-point window, thereby creating a new ear. The two
unpaired endpoint deletions give the last two lines of \eqref{rec}.
For $m=2$ their sum is $-(Q_3\sh Q_0)$.

Put $p_z(j)=q(x_{j-1},a,x_j,z)$ and $R_j=R(x_{j-1},a,x_j,b,c)$. We apply \eqref{rec} to the following list of $2k+3$ points:
\[
 (x_0,a,x_1,a,\ldots,a,x_k,b,c).
\]
For $k\ge2$ the first endpoint term vanishes because $Q_0$ contains
$a$ twice. In the other endpoint term the shorter polygon is
$(x_0,a,\ldots,x_{k-1},a)$. Every four consecutive vertices contain
$a$ twice, so its ear expansion vanishes as well. The resulting identity is
\begin{equation}\label{tel}
 \sum_{j=1}^k L\big(p_c(1)\cdots p_c(j-1)\,R_j\,p_b(j+1)\cdots p_b(k)\big)=0 .
\end{equation}
Indeed each of the $k$ factors can accommodate at most one occurrence of $a$, counting the five-point factor before expanding it. Every vertex occurs in at least one factor. In the first sum only the last two windows can avoid two copies of $a$, and the very last removes no $a$, leaving $k$ copies for $k-1$ factors. Thus the surviving window is $(x_{k-1},a,x_k,b)$. In the second sum only $(x_{k-1},a,x_k,b,c)$ survives with positive sign. The remaining $P_{k-1}$ has a forced rightmost ear at each step and contributes $p_c(1)\cdots p_c(k-1)$. The first sum appends $p_b(k)$ to the corresponding shorter identity. Induction proves \eqref{tel} by \eqref{odd}.

\begin{lemma}\label{five}
For every word $T$ of length $k-1$ one has $L(R(v_0,\ldots,v_4)T)=0$ in $W_k$.
\end{lemma}
\begin{proof}
Fix three distinct points $a,x_1,c$ and a point $b$ outside this triple. Realize any prescribed string $T=p_b(2)\cdots p_b(k)$ by solving successively for $x_2,\ldots,x_k$. Each equation is fractional linear, and a nondegenerate letter keeps the three points for the next step distinct. Let
\[
 H(u,b)=L(R(u,a,x_1,b,c)T).
\]
For a projectivity $\pi$ interchanging two of $a,x_1,c$ and fixing the third, compare \eqref{tel} at $x_0=u$ and $x_0=\pi u$. Beyond the first term all dependence on $u$ is through $q(u,a,x_1,c)$, which changes sign. Thus $H(\pi u,b)=-H(u,b)$. By alternation the same holds in the second variable. In this step $T$ is held fixed and its realizing points are chosen anew for the changed $b$.

It follows that $H(\pi u,\pi b)=H(u,b)$. Yet applying $\pi^{-1}$ simultaneously to the five arguments of $R$ interchanges two fixed points, so projective invariance gives $H(\pi u,\pi b)=-H(u,b)$. Division by two proves the claim. These comparisons can first be made over a rational function field with generic coordinates and then specialized. In particular, accidental coincidences of the realizing points require no division by a vanishing difference.
\end{proof}

\subsection{Proof of Theorem A}
By the first-position version of \eqref{move}, Lemma~\ref{five} holds in every position. Proposition~\ref{sign}, the five-term presentation and \eqref{shuffle} now define a map
\[
 \coL_k(B_2(F))\longrightarrow W_k,\qquad
 \{z_1\}_2\otimes\cdots\otimes\{z_k\}_2\longmapsto L(z_1,\ldots,z_k).
\]
It is onto by Lemma~\ref{span}. Equation~\eqref{delta} makes it inverse to the map induced by $\Delta_k$. This proves Theorem~\ref{A}.\hfill$\square$

\begin{cor}[Higher Gangl formula]\label{gangl}
Let $Z_k$ be the subspace generated by the reflection and inversion sums of \cite[Conjecture 4.3]{MR}, including inversion at $1$. Then
\[
 N_k=Z_k=\ker\Delta_k.
\]
Hence the map of \cite[Conjecture 4.4]{MR} is an isomorphism.
\end{cor}
\begin{proof}
The dilogarithm symmetries give $Z_k\subseteq\ker\Delta_k$. The inversion sum in the first slot at $1$ is $2L(1,T)$, giving the reverse inclusion by Theorem~\ref{A}. If the inversion sums are taken first in generic position, specialize the first variable to $1$.
\end{proof}
This leaves the separate question of whether $N_k$ itself vanishes. The quotient used above cannot decide that question.

\section{Nielsen relations with two varying arguments}\label{two}
We return to $V_k$. In particular $e$ is retained. A string such as $(03)^a$ denotes a list of labels, whereas a parenthesized group of four digits in a word denotes one letter. We write $P$ for $P_m$ when the length determines $m$. Every odd list used below satisfies the hypothesis of Lemma~\ref{collision}.

\subsection{Three ear computations}
Let $v_j\in\{1,4\}$ and $u_j\in\{1,3,4\}$. Define
\begin{align*}
 X_a(v_1,\ldots,v_\ell)&=P((03)^a\,v_1\,0\,v_2\,0\cdots0\,v_\ell\,2),\qquad a\ge1,\\
 Y(u_1,\ldots,u_h)&=P(u_1\,0\,u_2\,0\cdots0\,u_h\,2),\\
 Z_{a,b}&=P((03)^a\,014(04)^{b-1}\,2),\qquad a\ge0,\quad b\ge2 .
\end{align*}
In a polygon with every other vertex labelled $0$ and all remaining labels different from $0$, each face has opposite zeros. The coefficients of its possible last ears sum to $\sum_{j=0}^{2m-2}(-1)^j=1$. Its tensor is therefore $e^m$. This also holds with any fixed label in place of $0$.

\begin{lemma}\label{xy}
With products denoting concatenation in increasing order,
\begin{align}
 Y(u_1,\ldots,u_h)&=\prod_{j=1}^{h-1}(u_j\,0\,u_{j+1}\,2),\label{y}\\
 X_a(v)&=e^{a-1}(03v2),\notag\\
 X_a(v_1,\ldots,v_\ell)&=X_a(v_1,\ldots,v_{\ell-1})(v_{\ell-1}\,0\,v_\ell\,2)\notag\\
 &\quad-X_a(v_2,\ldots,v_\ell)i(3\,v_1\,0\,v_2)\qquad(\ell\ge2).\label{x}
\end{align}
Moreover $Z_{a,b}=0$.
\end{lemma}
\begin{proof}
In $Y$ the windows $(u_j,0,u_{j+1},0)$ and $(0,u_{j+1},0,u_{j+2})$ both give $e$ and leave the same polygon with opposite signs. Only the rightmost window remains. Recursion gives \eqref{y}.

In $X_a$ the windows starting from $0$ through $2a-3$ give identical contributions with alternating signs and cancel. For a single $v$ the remaining window is $03v2$ and the smaller tensor consists of $e$'s. For $\ell\ge2$ the window $03v_10$ has equal cyclic neighbours. The next one gives the negative term of \eqref{x}. Pairing the remaining windows as for $Y$ leaves only the rightmost one. In particular, writing $4^b$ for $b$ copies of label $4$, we get
\begin{align}
 X_a(4^b)&=0\qquad(b\ge2),\notag\\
 X_a(1,4^b)&=e^{a-1}\big((0312)(1042)-(0342)i(3104)\big)e^{b-1}
 \quad(b\ge1).\label{x4}
\end{align}
Indeed for two identical entries both appended letters are $e$, and for the second identity the recursion appends $e$ after the first pair.

In $Z_{a,b}$ the window $0140$ vanishes. The window $1404$ and the final window both yield $e$ and leave the same polygon with opposite signs. Intervening windows cancel in pairs. This proves the case $a=0$. Otherwise the windows starting at $0,\ldots,2a-2$ sum to $Z_{a-1,b}e$. The window $3014$ gives $-X_a(4^b)i(3014)=0$. Induction finishes the proof.
\end{proof}

\subsection{A relation for adjacent entries}
Let $a+b=k$ with $a\ge1$, $b\ge2$, and set $w=(03)^a\,01(04)^b\,2$. Deleting the final $4$ or the final $2$ gives opposite copies of $e^k$. The remaining deletions that avoid equal neighbours are the first $0$ and the two zeros flanking $1$. They have even positions. Consequently
\begin{align*}
 E(w)&=Y(3^a,1,4^b)+X_a(1,4^b)+Z_{a,b}\\
 &=e^{a-1}\big((3012)(1042)+(0312)(1042)-(0342)i(3104)\big)e^{b-1}.
\end{align*}
Write $J_{a,b}(x,y)=L(e^{a-1}[x][y]e^{b-1})$, allowing also $b=1$. The Klein four symmetries give $(3012)=(0321)$, $(1042)=(0124)$ and $i(3104)=(0134)$. Thus
\begin{equation}\label{J}
 J_{a,b}(0321,0124)+J_{a,b}(0312,0124)=J_{a,b}(0342,0134).
\end{equation}

\subsection{The two end positions}
\begin{lemma}\label{endpair}
For $n=k-2\ge1$ one has $L(e^n[x][y])=0$ for all $x,y\in F^\times$.
\end{lemma}
\begin{proof}
Consider $w'=(30)^n\,3101042$. For $v\in\{2,4\}$ and $(u,v)$ among $(4,2),(0,2),(0,4)$ put
\[
 W_n(v)=P((30)^n310v),\qquad T_n(u,v)=P((30)^n3101uv).
\]
For $n\ge0$ we claim
\begin{equation}\label{WT}
 W_n(v)=(310v)\sh e^n,\qquad
 T_n(u,v)=\big((310v)(01uv)\big)\sh e^n.
\end{equation}
Here $(01uv)=e$ if $u=0$. At $n=0$ the windows $3101$ and $101u$ in $T_0$ cancel. For $n>0$ the windows internal to $(30)^n3$ cancel. Across its end $3031$ contributes $e$ and $0310$ vanishes. The same two windows in $T_n$ as at $n=0$ still cancel. The remaining terms give
\[
 W_n=W_{n-1}e+e^n(310v),\qquad
 T_n=T_{n-1}e+W_n(01uv),
\]
the shuffle recursions sorted by final letter.

In $w'$ only deletions at $0,2n,2n+1,2n+4,2n+5,2n+6$ need be kept. In this order they give
\begin{align*}
 E(w')={}&X_n(1,1,4)+Y(3^n,1,1,4)-Y(3^{n+1},1,4)\\
         &+T_n(4,2)-T_n(0,2)+T_n(0,4).
\end{align*}
The second line disappears modulo shuffles by \eqref{WT}. Since $X_n(1,1)=0$, \eqref{x} gives $X_n(1,1,4)=-X_n(1,4)e$. Add the preceding subsection's boundary at $(a,b)=(n,2)$. Writing $x=(3012)$ and $y=(1042)$ as letters, we obtain modulo shuffles
\begin{align*}
 E((03)^n\,0104042)+E(w')
 &\equiv e^{n-1}xye+e^{n-1}xey-e^nxy\\
 &\equiv -(n+1)e^nxy.
\end{align*}
The last line uses $e\sh(e^{n-1}xy)$. Both boundaries are killed by $L$. Fixing the first three marked points and varying points $3$ and $4$ realizes the two cross-ratios independently. Specialization from generic parameters gives all nonzero values, including $1$.
\end{proof}

\subsection{Moving the pair into the interior}
Reversal gives $J_{a,b}(y,x)=(-1)^{k+1}J_{b,a}(x,y)$. Hence Lemma~\ref{endpair} treats both end positions. If $a,b\ge2$, \eqref{J} holds also for the transpose of $J=J_{a,b}$. For $\rho=\pm1$ put
\[
 H(x,y)=J(x,y)+\rho J(y,x),\qquad \epsilon=(-1)^k.
\]
Then $H(y,x)=\rho H(x,y)$ and $H(1/x,1/y)=\epsilon H(x,y)$.
Let $R_p$ denote
\[
 H(0321,0124)+H(0312,0124)-H(0342,0134)
\]
with every label $j$ replaced by $p_j$. Each $R_p$ vanishes by \eqref{J}. For each sign pair the following signed sum equals $2H(0123,0421)$, with $R$ suppressed in every entry.
{\small
\[
\begin{array}{cc|l}
\epsilon&\rho&\text{signed permutations}\\ \hline
+&+&+21043+23401-43210-40123+10423\\
 &&\quad+04312+01243-32104-34012+12304\\
+&-&+24310+21034+24301-21043\\
-&+&+21034-21043+23401+23410\\
-&-&+02134+12034-01243-20134+21043-10243
\end{array}
\]}

For a direct check replace $abcd$ by the least of $abcd,badc,cdab,dcba$. Choose the least ordered pair among the original, the swapped pair, the simultaneously inverted pair and its swap, with coefficients $1,\rho,\epsilon,\rho\epsilon$. Inversion replaces $abcd$ by $cbad$. Expanding three terms per permutation and collecting gives the stated identity. Appendix~\ref{checks} supplies the corresponding check.

Take $(\infty,0,1,1-x,1-1/y)$ for the five points. The two target letters are $x,y$. After specialization both signs of $H$ vanish, so $J$ vanishes.

\begin{proof}[Proof of Theorem~\ref{B}]
Set $U(u,w,v)=L(e^u[x]e^w[y]e^v)$ with $u+w+v=k-2$. The result for $w=0$ is the preceding calculation. For $w>0$ shuffle an $e$ into the word with one fewer middle $e$. Counting positions gives
\[
 wU(u,w,v)=-(u+1)U(u+1,w-1,v)-(v+1)U(u,w-1,v+1).
\]
Induction on $w$ proves the result. Taking either or both parameters equal to $1$ includes the cases with fewer varying arguments.
\end{proof}

\section{Weight eight and depth four}\label{eight}
\subsection{One remaining pattern}
Write $I(x,y,z,w)=L_4(x,y,z,w)$ and let $N^j$ be spanned by words with at least $j$ occurrences of $e$. Thus $N^1=N_4$. Theorem~\ref{B} gives $N^2=0$. We will first prove $N^1=N^2$, so that this computation can be checked independently of the general two-argument reduction. By \eqref{move}, in $N^1/N^2$ it suffices to kill
$H(t,u,v)=I(t,u,v,1)$.

\subsection{Six marked points}
Use the following five odd lists $p_j$. The last column counts terms after moving the unique $e$ to the end, before simultaneous inversion and after combining identical words.
\[
\begin{array}{c|c|r}
 j&p_j&\text{terms}\\ \hline
1&01010202345&7\\
2&01012030405&9\\
3&01012034505&7\\
4&01012131345&6\\
5&01021231345&4
\end{array}
\]
For a permutation $\sigma$ of the six labels, let $\sigma p_j$ denote relabelling, with the order of the positions unchanged. Put $E_1(p)$ equal to the part of $E(p)$ with exactly one $e$. In each of the five boundaries the part with no $e$ cancels already in the word space. The lists have no equal cyclic neighbours. Hence $I(E_1(\sigma p_j))=0$ modulo $N^2$ by Lemma~\ref{collision} and \eqref{odd}.

\begin{prop}[Integer identity]\label{cert}
With the coefficients $c_{j,\sigma}$ of Appendix~\ref{table}, the tensor
\begin{equation}\label{z}
 Z=\sum_{j,\sigma} c_{j,\sigma} E_1(\sigma p_j)
     -12(0123)(0324)(0425)e
\end{equation}
satisfies $Z+\iota Z=0$ modulo shuffles, where $\iota$ inverts all four letters simultaneously and fixes $e$.
\end{prop}
\begin{proof}
We give the finite calculation in a form using only additions of integers. Keep a separate basis letter for each Klein four orbit of cross-ratios, with $e$ one further letter. On words define the linear operator
\[
 T(a)=a,\qquad
 T(a_1\cdots a_m)=
 T(a_1\cdots a_{m-1})a_m-T(a_2\cdots a_m)a_1 .
\]
For a word $b_1\cdots b_m$, the coefficient of this word in $T(U)$ is the coefficient pairing of $U$ with $[\cdots[[b_1,b_2],b_3],\ldots,b_m]$. This follows by expanding the last bracket. It also shows why repeated letters must be counted with multiplicity.

On the finite alphabet in use, the annihilator of the shuffle subspace consists of primitive tensors for the coproduct making each letter primitive. By the primitive element theorem for enveloping algebras in characteristic zero, these are the free Lie polynomials. Left-normed brackets span them by Jacobi. Thus it suffices to obtain the zero coefficient table for $T(Z+\iota Z)$.

For reproducibility, use the following loops, starting with empty integer tables. All indexing of positions starts at zero.
\begin{enumerate}
\item For each row in Appendix~\ref{table} and each indicated permutation, relabel the specified lists. Expand each of the eleven deletions by \eqref{ears}, including the deletion sign. Discard adjacent equalities and use $e$ for opposite equalities. For four distinct digits take the least Klein representative after the prescribed inversion.
\item Collect identical words before discarding any level. For each list the coefficients at level zero are all zero. Retain the level-one terms and multiply by the signed row coefficient. The total number of list-permutation pairs is $142$.
\item Subtract $12$ at the target in \eqref{z}. For each resulting word $w$ with coefficient $c$, add $cT(w)$ and $cT(\iota w)$ to the output table. The number of keys with nonzero coefficient is zero.
\end{enumerate}
The exact data and two implementations of this calculation are included below and in the accompanying files. The calculation tests the displayed combination directly and requires no rank inference.
\end{proof}

\subsection{Proof of Theorem C}
Equation~\eqref{shuffle} gives $I(\iota Z)=I(Z)$, so Proposition~\ref{cert} implies $I(Z)=0$. The boundary terms vanish modulo $N^2$. Take
\[
 (x_0,\ldots,x_5)=(\infty,0,1,1-t,1-tu,1-tuv).
\]
Then $(0123)=t$, $(0324)=u$, $(0425)=v$. Thus $12H(t,u,v)=0$ in $N^1/N^2$. The specialization to any nonzero $t,u,v$ preserves $N^2$, since its two fixed unit letters either survive or the whole term drops in depth. Division by $12$ and \eqref{move} give $N^1=N^2$. Theorems~\ref{B} and~\ref{A} give the asserted isomorphism.\hfill$\square$

\section{The remaining Nielsen relations}
For $k\ge4$, Theorems~\ref{A} and~\ref{B} leave the finite filtration
\[
 \ker\Delta_k=N_k^1\supseteq N_k^2\supseteq\cdots
       \supseteq N_k^{k-2}=0.
\]
The first step would express $L_k(1,z_2,\ldots,z_k)$ as a sum of classes with at least two arguments equal to $1$. At $k=4$ this suffices. For larger $k$ the same step can leave a nonzero expression in the next quotient. A uniform proof must also control these successive expressions.

One concrete question suggested by the certificate in Section~\ref{eight} is whether its six-point relations admit a proof that remains valid after adjoining an arbitrary prefix of varying arguments. Shuffle alone does not permit this operation. Shuffling a word with the prefixed word introduces terms in which letters enter the prefix, and these terms must be accounted for.

\appendix
\section{The integer certificate}\label{table}
A permutation is written as the string $\sigma(0)\cdots\sigma(5)$. An entry $23$ in the first column assigns the same coefficient to both lists $p_2$ and $p_3$. Each string in a row has the indicated coefficient. Unlisted coefficients are zero.
\begin{center}
\small
\begin{tabular}{crl}
$j$&$c$&$\sigma$\\ \hline
1&$-2$&\texttt{012354 014532 021354 024531 031254 031452 032154}\\
&&\texttt{032451 034512 034521 041325 042315}\\
1&$2$&\texttt{012453 013254 013452 014523 021453 023154 023451}\\
&&\texttt{024513 041235 042135 043125 043215}\\
23&$-2$&\texttt{012354 014532 021354 024531 031254 031542 032154}\\
&&\texttt{032541 034512 034521 045132 045231}\\
23&$2$&\texttt{012543 013254 013542 014523 021543 023154 023541}\\
&&\texttt{024513 045123 045213 045312 045321}\\
4&$-6$&\texttt{124503 214503 253104 324501 341205 342105}\\
4&$-4$&\texttt{104532 204531 301254 302154 304512 304521}\\
4&$-2$&\texttt{203145 301452 302451}\\
4&$2$&\texttt{201453 203451 301245 302145 402135 403125}\\
4&$4$&\texttt{104523 203154 204513}\\
4&$6$&\texttt{134502 234501 243105 314502 351204 352104}\\
5&$-4$&\texttt{201453}\\
5&$-3$&\texttt{013245 015423 023145 025413 203154 203541 204513}\\
&&\texttt{234501 243105 302145 305412 310542 312450 314502}\\
&&\texttt{320541 321450 351204 352104}\\
5&$-1$&\texttt{203451 402135 403125}\\
5&$1$&\texttt{302451}\\
5&$3$&\texttt{032145 035412 203145 204531 205413 230541 231450}\\
&&\texttt{253104 301254 302154 302541 304512 304521 324501}\\
&&\texttt{341205 342105}\\
5&$4$&\texttt{301452}\\
\end{tabular}
\end{center}

\section{Independent checks and scope of formalization}\label{checks}
\subsection{The lower levels in weight eight}
For a check independent of Theorem~\ref{B}, abbreviate $I(E(p))$ by $B(p)$ and write $N(a,b)=I(1,1,a,b)$, $K(a,b)=I(1,a,b,1)$. The following identities are evaluated in succession, discarding words with more unit letters only after that level has been shown to vanish:
\begin{align*}
 B(01010101203)&=I(0123,1,1,1),\\
 B(30303101042)+B(03030104042)&=-3N(0123,0421),\\
 -B(03030104042)+B(01010302024)&\\
 {}+B(02020301014)+B(04040103032)&=-2K(0123,0421).
\end{align*}
The first line follows by cancelling the shuffle of $(0312)$ with $e^3$ and reversing the remaining word. For the last two lines use the test of Proposition~\ref{cert} with the indicated multiples of the targets subtracted. The five points used after \eqref{J} realize both arguments independently. The shuffle relations give
\begin{align*}
 I(1,a,1,b)&=-2N(a,b)-K(a,b),\\
 I(a,1,1,b)&=N(a,b)-N(b,a)+K(a,b).
\end{align*}
Reversal treats all other placements. This gives a second finite route to $N^2=0$ in weight eight.

\subsection{Verification files}
The file \texttt{verify\_polygons.py} expands from the root face by shuffling the three branches. It compares this with the ear recursion in \texttt{verify\_nielsen4.py} and checks the integer combination by bracket pairings. The latter file also performs a separate rational elimination. The file \texttt{verify\_pair.py} checks the four short signed identities of Section~\ref{two}.

The Lean 4.19.0 file \texttt{Weight8.lean} implements the ear recursion and the transpose bracket calculation. Its theorem \texttt{WeightEight.certificate} proves four Boolean checks by \texttt{native\_decide}, which relies on \texttt{Lean.ofReduceBool}. These checks concern finite word identities. The theorem \texttt{kernel\_trivial} takes the kernel characterization and the interpretation of the certificate as explicit hypotheses. This certificate alone does not verify Theorem~\ref{C}.

\subsection{The critical kernel and the higher Gangl formula}
In the accompanying Lean~4.19.0 project, \texttt{PaperOne.lean}
contains the declarations \texttt{theoremA} and \texttt{higherGangl}
in the namespace \texttt{CMRR.Exact}. For $k\ge2$, the first proves
surjectivity and identifies the kernel with the rational span of
words beginning with $1$. The second identifies the two spans $N_k$
and $Z_k$ and constructs a linear inverse on the quotient. The file
\texttt{CorrectedRecursion.lean} verifies the scalar form of
\eqref{rec}, including its endpoint terms.

These proofs take a tower with specialization operations, arithmetic
data and a projective line with cross-ratios as parameters. The
structure \texttt{Sources} records seven hypotheses. They concern
repeated points and the existence of three distinct points, compatibility
of the cobracket with the defining relations, well-definedness of the
weight-two map, shuffle, simultaneous inversion, alternating deletion
for lists with distinct cyclic neighbours, and the polygon expansion
used in polarization. Lean checks the deductions from these inputs.
The construction of the data over an arbitrary characteristic-zero
field and the verification of all seven hypotheses for those data
remain outside this formalization.

\clearpage
\section*{Acknowledgments}
I thank my friend Yinwei Ma for generously helping me cover the cost of the AI tokens used in this project.

\section*{Use of AI and status of verification}
I used ChatGPT throughout this project. It developed much of the
argument, wrote most of this draft and generated the Lean proofs and
verification scripts.

Lean has checked the conditional proofs of Theorem~\ref{A} and
Corollary~\ref{gangl}, as well as the separate finite checks in weight
eight. Appendix~\ref{checks} describes the scope of these checks. I am
reviewing the arguments and the precise hypotheses of the cited results
and will revise the manuscript as this work progresses.

\end{document}